\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1.15in,top=1in,bottom=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A counterexample to the generalized Riemann hypothesis for the full Selberg class},
  pdfauthor={Adam Henriksson},
  pdfsubject={Zeros of Dirichlet series in the Selberg class},
  pdfkeywords={Selberg class, generalized Riemann hypothesis, Euler products, radial Fourier transforms, Lean 4}}
\newtheorem*{mainthm}{Main Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Sclass}{\mathcal S}
\newcommand{\Fou}{\mathcal F}
\newcommand{\spc}{\mathcal P}

\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\wt}[1]{\left\lVert #1\right\rVert_w}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\id}[1]{\texttt{\small\detokenize{#1}}}
\allowdisplaybreaks[1]
\renewcommand{\uppercasenonmath}[1]{}
\title[A counterexample in the full Selberg class]{A counterexample to the generalized\\
Riemann hypothesis for the full Selberg class}
\author[Adam Henriksson]{\NoCaseChange{Adam Henriksson}}
\date{18 December 2026}

\begin{document}
\begin{abstract}
There exists a function of degree~$25$ in the Selberg class with real Dirichlet
coefficients and a nonreal conjugate pair of zeros in the strip
$1/2<\operatorname{Re}s<1$. At every prime, the Euler factor is the reciprocal of a
polynomial of degree~$25$ whose roots all lie on the unit circle. This disproves the
generalized Riemann hypothesis for the full Selberg class.

The proof is unconditional. If the Riemann zeta function has a zero in this
strip, then $\zeta(s)^{25}$ supplies the counterexample.
Otherwise, an integrated Perron formula yields the estimate for primes in short
intervals needed to construct a family of entire functions $F_N$.

The construction adapts Qiyuan (Alex) Gu's radial Fourier method for producing
counterexamples to Selberg's orthogonality conjectures. For each sufficiently large
integer $N$, it prescribes the Dirichlet coefficient $a_N(p)=-1$ at $N^9$ primes near
$N^{16}$. A bound on the Fourier correction in a truncated Mellin integral yields
$F_N(s)=\zeta(25s)(1-N^{9-16s})+O(N^{-5/2})$ uniformly for
$11/20\leq\operatorname{Re}s\leq23/40$ and $|\operatorname{Im}s|\leq3$. Rouch\'e's
theorem then gives a simple real zero and a conjugate pair of simple nonreal zeros in
the interior of this rectangle.

We present a computer-assisted proof, verified in Lean~4. The results have not been independently reviewed.
\end{abstract}
\maketitle
\markboth{A counterexample in the full Selberg class}%
         {A counterexample in the full Selberg class}

\section{Introduction}

Selberg \cite{Selberg} introduced a class $\Sclass$ of Dirichlet
series containing the Riemann zeta function and the Dirichlet
$L$-functions of primitive characters. Selberg conjectured
that the nontrivial zeros of each function in this class lie on the
critical line \cite[\S1]{CG}. More precisely, the generalized Riemann
hypothesis for $\Sclass$ states that if
$F\in\Sclass$, $F(s)=0$ and $0<\re s<1$, then $\re s=1/2$
\cite[p.~26, Conjecture~2]{Dixit}. The following theorem disproves
this conjecture.

\begin{mainthm}
There is a function $F$ of degree $25$ in the Selberg class with real
Dirichlet coefficients and a conjugate pair of zeros $\rho,\bar\rho$
satisfying
\[
             \frac12<\re\rho<1,\qquad \im\rho>0.
\]
At every prime $p$ the Euler factor is $1/P_p(p^{-s})$, where $P_p$
is a polynomial of degree $25$ with all its roots on the unit circle.
\end{mainthm}

If $\zeta(s)$ has a zero in the right half of the open critical strip,
$\zeta(s)^{25}$ gives an example. Taking the $25$th power changes the
multiplicities of the zeros and leaves their positions unchanged.
The local denominators in this case are $(1-X)^{25}$.

If there is no such zero, the construction below gives a family of
entire functions. For each of them Theorem~\ref{main} locates a simple
real zero and a conjugate pair of simple nonreal zeros. The two
cases settle the question for the full Selberg class without deciding
the Riemann hypothesis for the zeta function.

\newpage
\subsection{The Selberg class}
Write $s=\sigma+i\tau$. A function $F$ belongs to the Selberg class
if the following conditions hold \cite{Dixit,Selberg}. The Dirichlet series
$F(s)=\sum_{n\ge1}a(n)n^{-s}$ converges absolutely for $\sigma>1$.
The coefficients satisfy $a(1)=1$ and $a(n)\ll_\eps n^\eps$ for every $\eps>0$.
For some integer $m\ge0$, $(s-1)^m F(s)$ extends to an entire function
of finite order. There is a functional equation
\[
 \Lambda(s)=\omega\overline{\Lambda(1-\bar s)},\qquad
 \Lambda(s)=Q^s\prod_{j=1}^r\Gamma(\lambda_j s+\mu_j)F(s),
\]
where $Q,\lambda_j>0$, $\re\mu_j\ge0$ and $|\omega|=1$.
The equation is an identity of meromorphic functions. The degree is
$2\sum_j\lambda_j$. Finally, for $\sigma>1$,
\[
 F(s)=\exp\left(\sum_p\sum_{k\ge1} b(p^k)p^{-ks}\right),
 \qquad b(p^k)\ll p^{k\theta}
\]
for some $\theta<1/2$. Here and below $p$ runs over the primes.
In both constructions the logarithmic series converges absolutely in
this half-plane. In fact $|b(p^k)|\le 25/k$.

\subsection{The entire functions}
Let $\pi(x)$ be the number of primes up to $x$. The estimate needed
for the construction is
\begin{equation}\label{primes}
 \pi(x+x^{4/5})-\pi(x)\gg\frac{x^{4/5}}{\log x}
 \qquad (x\ \text{real and sufficiently large}).
\end{equation}
All logarithms are natural.

\begin{theorem}\label{main}
Assume \eqref{primes}. For every sufficiently large integer $N$ there
is an entire function $F_N\in\Sclass$ of degree $25$ with real
Dirichlet coefficients. At each prime $p$ the Euler factor is $1/P_p(p^{-s})$,
where $P_p$ has degree $25$ and all its roots have modulus one.
For each integer $j$ with $|2\pi j|\le 32\log N$ the disk
\[
 \left|s-\left(\frac9{16}+\frac{2\pi i j}{16\log N}\right)\right|
                       <\frac1{16\log N}
\]
contains exactly one zero of $F_N$, counted with multiplicity.
\end{theorem}

The estimate \eqref{primes} follows, for instance, from Guth and Maynard
\cite[Corollary~1.3]{GM} with $\eps=1/10$, since
$17/30+1/10<4/5<99/100$. Together with Theorem~\ref{main} this gives
the whole family unconditionally, as in \cite{First}. The Lean proof
of the Main Theorem \cite{Formal} needs \eqref{primes} only when
$\zeta$ has no zero in $1/2<\sigma<1$. Section~\ref{sec:prime} proves
the estimate in that case.

\subsection{Choice of the prime coefficients}
The construction uses Gu's radial Fourier method \cite[\S2 and
Appendix~A]{Gu}. The coefficients at a finite set of primes are
prescribed first. A correction at larger primes gives the functional
equation. The point of Lemma~\ref{cut} is to bound the contribution
of these larger primes near the zeros.

Take $N^9$ primes just above $N^{16}$
and put $a(p)=-1$ at these primes. The sum of the corresponding terms is close to
$-N^{9-16s}$. Including the term at $n=1$ gives the approximation
$1-N^{9-16s}$. Its real zero is $9/16$ and the other zeros are spaced
$2\pi/(16\log N)$ apart on the same vertical line. The choice of local factors in
Section~\ref{sec:euler} accounts for the factor $\zeta(25s)$ in
Proposition~\ref{approx}.

The estimates for the Dirichlet series in
Sections~\ref{sec:correction}--\ref{sec:axioms} give absolute
convergence for $\sigma\ge3/5$. Since $9/16<3/5$, they do not justify
summing the series at the centers of the disks in Theorem~\ref{main}.
Section~\ref{sec:zeros} uses a truncated Mellin integral to estimate
$F_N(s)$ on these disks.

\section{Correction at large primes}\label{sec:correction}

In Sections~\ref{sec:correction}--\ref{sec:zeros} assume \eqref{primes}
and take $N$ large. On $\R^{25}$ use the Fourier transform $\Fou$
with kernel $e^{-2\pi i x\cdot y}$. Let $\sigma_r$ be the uniform
probability measure on the sphere of radius $r$. Identify a measure
$\mu$ on $(0,\infty)$ with $\int\sigma_r\dd\mu(r)$, so that
$\delta_r$ represents $\sigma_r$. For radial distributions see
Grafakos and Teschl \cite[\S3]{GT}. Put
\[
 R=N^{-1},\quad Y=N^{25},\qquad r_n=\frac{n^{1/25}}{N^2},\qquad
 V(z)=\sum_{n\ge1} z_n\delta_{r_n}.
\]
In particular $r_n<R$ exactly when $n<Y$.
Take real sequences and locally finite signed Radon measures on
$(0,\infty)$ for which the respective norms below are finite.
\[
 \norm{z}=\sum_{n\ge1}|z_n|n^{-3/5},\qquad
 \wt{\mu}=\int_0^\infty r^{-15}\dd|\mu|(r),\qquad
 \wt{V(z)}=N^{30}\norm{z}.
\]
The sequence space is a weighted $\ell^1$ space. Multiplication by $r^{-15}$
identifies the second space isometrically with the finite signed measures.
Hence both spaces are complete. The radial distribution is tempered since
$\sup_x |x|^{15}|\phi(x)|<\infty$ for every Schwartz function $\phi$.

\subsection{Approximation by prime radii}
For $0<r<R$ set $D_r=0$. Otherwise let $x=(N^2r)^{25}$ and let $D_r$
be the uniform average of $\delta_{r_p}$ over primes $x<p\le x+x^{4/5}$.
There is at least one such prime by \eqref{primes}, since $x\ge Y$.
Put $D\mu=\int D_r\dd\mu(r)$. The weights are measurable functions of $r$.
Each radius $u=r_p$ in the average satisfies $u/r=(p/x)^{1/25}$, whence
\begin{equation}\label{nodes}
 0\le u-r\ll r x^{-1/5}=r(N^2r)^{-5}.
\end{equation}
Thus $\wt{D\mu}\le\wt{\mu}$ and $D\mu$ is supported at $r_p$ with $p>Y$.

\begin{lemma}\label{kernel}
The operator $K=\Fou(I-D)$ maps the weighted measure space to itself
and has operator norm $O(N^{-5})$.
\end{lemma}
\begin{proof}
The Fourier transform of $\sigma_r$ at $y$ is $J(r|y|)$. The first
coordinate of a point uniformly distributed on the unit sphere gives
\[
 J(v)=\frac{\int_{-1}^1 e^{-2\pi i v u}(1-u^2)^{11}\dd u}
                 {\int_{-1}^1(1-u^2)^{11}\dd u}.
\]
Both $J$ and $J'$ are $O((1+v)^{-12})$ for $v\ge0$. Indeed,
integrating by parts twelve times gives the asserted decay, since the
polynomial amplitudes vanish to order eleven at both ends.
With $A$ the area of the unit sphere, the radial density of $K\delta_r$ is
\[
 k(r,t)=A t^{24}\left(J(rt)-\int J(ut)\dd D_r(u)\right).
\]
For $r\ge R$, use \eqref{nodes} and the derivative bound on $[rt,ut]$.
For $r<R$, the bound for $J$ suffices. Thus
\[
 |k(r,t)|\ll t^{24}(1+rt)^{-12}
 \begin{cases}
 1,&r<R,\\
 rt(N^2r)^{-5},&r\ge R .
 \end{cases}
\]
On substituting $v=rt$, the integrals of $v^9(1+v)^{-12}$ and
$v^{10}(1+v)^{-12}$ converge. Consequently
\[
 r^{15}\int_0^\infty t^{-15}|k(r,t)|\dd t
 \ll \begin{cases}r^5,&r<R,\\ N^{-10},&r\ge R.\end{cases}
\]
Integration against $r^{-15}\dd|\mu|(r)$ gives the bound and justifies
Fubini's theorem. For a radial Schwartz function $\phi$ the pairing
with $k(r,t)$ is $(\delta_r-D_r)(\Fou\phi)$. Integration in $r$ gives
$((I-D)\mu)(\Fou\phi)$. Rotation averaging gives the general case.
\end{proof}

\subsection{The linear operator}
The correction is that of Gu \cite[Lemmas~2.2 and A.2]{Gu}. In the
notation of Appendix~A of \cite{Gu}, take $L=N^2$, weight $r^{-15}$
and interval length $x^{4/5}$. The construction of the Euler product uses the
three estimates in \eqref{Tb}. The estimate for the zeros also
requires the dependence on $N$ in Lemma~\ref{kernel}.
Define $Tz$, supported on primes $p>Y$, by
\[
 V(Tz)=-D(I+K)^{-1}V(z).
\]
For large $N$ the inverse is given by the norm-convergent Neumann series.
Writing $\mu=(I+K)^{-1}V(z)$ gives
\begin{equation}\label{fixed}
 V(z+Tz)=(I+K-D)\mu=(I+\Fou)(I-D)\mu .
\end{equation}
The right side is Fourier invariant since $\Fou^2$ is reflection on
tempered distributions and the input is radial. In the weighted measure
space the identity $(I+K)^{-1}=I-K(I+K)^{-1}$ gives
\begin{equation}\label{split}
 V(z+Tz)=(I-D)V(z)+DK(I+K)^{-1}V(z).
\end{equation}

Let $e_n$ be the sequence equal to $1$ at $n$ and $0$ elsewhere.

\begin{lemma}\label{linear}
For all sufficiently large $N$ and every $z$ in the sequence space,
\begin{equation}\label{Tb}
 \norm{Tz}\le \frac{64}{63}\norm z,\quad
 \norm{Te_1}\le\frac1{63},\qquad
 \sup_p |(Tz)_p|\le\tfrac12\norm z.
\end{equation}
\end{lemma}
\begin{proof}
Take $N$ so large that $\norm K_{\rm op}\le1/64$. Then
$\norm{(I+K)^{-1}}_{\rm op}\le64/63$. Since $\wt{D\mu}\le\wt\mu$ and
$\wt{V(z)}=N^{30}\norm z$, this proves the first inequality.
For the second, $r_1=N^{-2}<R$ gives $D\delta_{r_1}=0$. In
\eqref{split} only the last term contributes to $V(Te_1)$, giving
the extra factor $1/64$.

For the last inequality, $r_p$ occurs in $D_r$ only if $r\le r_p$ and
$x<p\le x+x^{4/5}\le2x$. Its weight is $O(p^{-4/5}\log p)$ by
\eqref{primes}. Since $r_p^{15}=p^{3/5}N^{-30}$,
\[
 |(Tz)_p|\ll p^{-4/5}\log p\cdot r_p^{15}\wt{\mu}
        \ll p^{-1/5}\log p\cdot\norm z.
\]
The supremum of $p^{-1/5}\log p$ over $p>Y$ tends to zero.
\end{proof}

\section{An Euler product with prescribed prime coefficients}\label{sec:euler}

For $-1\le t\le1$ let
\[
 P_t(X)=1-tX+tX^{24}-X^{25}=(1-tX)-X^{24}(X-t).
\]
The coefficient of $X$ in $1/P_t(X)$ is $t$. Two cases used below are
\[
 P_0(X)=1-X^{25},\qquad P_{-1}(X)=(1+X)(1-X^{24}).
\]
For every $t$ in the given interval, all the roots of $P_t$ have
modulus one. In fact, for $|X|<1$,
\[
 |1-tX|^2-|X-t|^2=(1-t^2)(1-|X|^2)\ge0.
\]
Since $1-tX\ne0$, this gives $|X^{24}(X-t)|<|1-tX|$.
The identity $X^{25}P_t(1/X)=-P_t(X)$ excludes roots outside the
circle. Repeated roots are allowed. For example, $-1$ is a double
root of $P_{-1}$.

Let $\spc$ consist of the first $N^9$ primes in
$(N^{16},N^{16}+N^{64/5}]$. By \eqref{primes} the number of primes in
this interval is $\gg N^{64/5}/\log N$, which exceeds $N^9$ for large $N$.
Put
\[
 v=-\sum_{p\in\spc}e_p,\qquad
 \norm v\le N^9(N^{16})^{-3/5}=N^{-3/5}\le1/40.
\]
It remains to determine the coefficients at the primes above $Y$.
Write $c=v+u$, where $u$ is supported on these primes. The aim is
to choose $u$ so that the coefficients of the Euler product with
local denominators $P_{c_p}$ give a Fourier invariant measure.

\subsection{Control of the higher terms}
With Dirichlet convolution as multiplication the sequence space is a
Banach algebra. The norm is submultiplicative since $(mn)^{-3/5}=m^{-3/5}n^{-3/5}$.
Let $c,c'$ be supported on primes with $\norm c,\norm{c'}\le1/8$. Put
\[
 B_p(c)=c_p e_p-c_p e_{p^{24}}+e_{p^{25}},\qquad
 a(c)=\prod_p\left(\sum_{j\ge0}B_p(c)^j\right),\qquad
 U(c)=a(c)-e_1-c .
\]
Here $B_p(c)^0=e_1$. These series converge in norm. In fact, with
$\delta=2^{-13}$, $\eta=1/25000$ and $b=63/500$,
\begin{align*}
 \sum_p\norm{B_p(c)}
 &\le(1+\delta)\norm c+\eta< b,\\
 \sum_p\norm{B_p(c)-B_p(c')}&\le(1+\delta)\norm{c-c'} .
\end{align*}
Here the weight of $p^{24}$ divided by that of $p$ is
$p^{-69/5}\le\delta$, and
$\sum_p p^{-15}\le 2^{-15}+2^{-14}/14<\eta$.
Products with $k$ factors $B_p$ are indexed by nondecreasing prime
tuples, allowing repetitions. Bounding their norms by the sum over
all ordered tuples gives $b^k$. Replacing one factor at a time gives
the bound $k b^{k-1}(1+\delta)\norm{c-c'}$ for the difference.
In the linear term subtracting $c$ leaves only the contributions from
$p^{24}$ and $p^{25}$. Therefore
\begin{equation}\label{Uestimate}
 \begin{split}
 \norm{U(c)}&\le\delta/8+\eta+b^2/(1-b)< 21/1000,\\
 \norm{U(c)-U(c')}&\le
 \big\{\delta+(1+\delta)((1-b)^{-2}-1)\big\}\norm{c-c'}
 \le\tfrac13\norm{c-c'} .
 \end{split}
\end{equation}
Only exponents at least two within a local factor, or products involving
at least two different primes, contribute to $U(c)$. Thus it is supported
on composite integers.

\subsection{Imposing the Fourier identity}
For a sequence $u$ supported on primes $p>Y$ with $\norm u\le1/10$, put
\[
 z=e_1+v+U(v+u),\qquad \mathcal M(u)=Tz.
\]
Then $\norm{v+u}\le1/8$. By \eqref{Tb} and \eqref{Uestimate},
\[
 \norm{\mathcal M(u)}
 \le \frac1{63}+\frac{64}{63}\left(\frac1{40}+\frac{21}{1000}\right)
 <\frac1{10},\qquad
 \operatorname{Lip}(\mathcal M)\le\frac{64}{189}<1 .
\]
The contraction theorem gives a fixed point $u$ on this closed ball.
Put $c=v+u$ and $a=a(c)$. By \eqref{Tb},
$|u_p|\le(1+1/40+21/1000)/2<1$. Since the supports of $u$ and $v$
are disjoint, $|c_p|\le1$ for every $p$.
Now $a=e_1+c+U(c)=z+Tz$, so \eqref{fixed} gives
$\Fou V(a)=V(a)$.

\section{Verification of the Selberg axioms}\label{sec:axioms}

\subsection{The Dirichlet series}
Write $a_N(n)=a(n)$ for the coefficients just constructed and put
\[
 F_N(s)=\sum_{n\ge1}a(n)n^{-s}=\prod_p P_{c_p}(p^{-s})^{-1}.
\]
For $\sigma\ge3/5$, $\sum_{n\ge1}|a(n)n^{-s}|\le\norm a$, so the product
formula follows by evaluating the convolution product at $s$.
In particular $a(1)=1$ and $a(p)=c_p$.
Writing $P_{c_p}(X)=\prod_{\ell=1}^{25}(1-\alpha_{p,\ell}X)$ gives
$|\alpha_{p,\ell}|=1$. Hence $|a(p^k)|\le\binom{k+24}{24}$ and
$|a(n)|\le d_{25}(n)\ll_\eps n^\eps$, where $d_{25}$ counts
ordered factorizations into $25$ positive factors. For the last bound,
$\binom{k+24}{24}\le25^k$ suffices for $p^\eps\ge25$ and the polynomial
growth in $k$ handles the finitely many remaining primes.
The logarithmic coefficients are
$b(p^k)=k^{-1}\sum_\ell\alpha_{p,\ell}^k$. Thus $|b(p^k)|\le25/k$,
and $\theta=0$ suffices. For $\sigma>1$ the logarithmic series
converges absolutely since
$\sum_p\sum_{k\ge1}p^{-k\sigma}/k=\log\zeta(\sigma)$.

\subsection{The functional equation}
The Fourier transform of $e^{-\pi t|x|^2}$ is
$t^{-25/2}e^{-\pi |x|^2/t}$. Hence, for $t>0$, the identity
$\Fou V(a)=V(a)$ gives
\[
 \Theta(t)=\sum_{n\ge1}a(n)e^{-\pi t r_n^2}
         = t^{-25/2}\Theta(1/t).
\]
This is the Gaussian case of the correspondence in Alfes, Kiefer and
Maz\'a\v{c} \cite[Theorem~1.4 and Remark~1.5]{AKM}.
For $t\ge1$, the inequality $r_n\ge r_1=N^{-2}$ gives
\[
 |\Theta(t)|\le e^{-\pi t/(2N^4)}
     \sum_{n\ge1}|a(n)|e^{-\pi r_n^2/2}\ll_N e^{-\pi t/(2N^4)}.
\]
Put $A_N(s)=(N^4/\pi)^{25s/2}\Gamma(25s/2)$.
For $\sigma>1$ the Mellin integral of the Gaussian at $r_n$ is
\[
 \int_0^\infty e^{-\pi t r_n^2}t^{25s/2}\frac{\dd t}{t}
    =(\pi r_n^2)^{-25s/2}\Gamma(25s/2)=A_N(s)n^{-s}.
\]
Splitting the integral for $\Theta$ at $1$ and replacing $t$ by $1/t$
in the first part gives
\begin{equation}\label{theta}
 \Lambda_N(s)= A_N(s)F_N(s)
 =\int_1^\infty \Theta(t)
 \left(t^{25s/2}+t^{25(1-s)/2}\right)\frac{\dd t}{t}.
\end{equation}
Absolute convergence justifies integration term by term in the original
integral on $(0,\infty)$. The right side in \eqref{theta} is entire,
is invariant under $s\mapsto1-s$, and respects complex conjugation.
On $|s|\le H$, $H\ge2$, the exponential majorant and the real gamma
integral bound it by $\exp(O_N(H\log H))$. Since $1/\Gamma$ is entire
of order one, $F_N$ is entire of finite order. There is one gamma
factor with $\lambda_1=25/2$, $\mu_1=0$ and $Q=(N^4/\pi)^{25/2}$.
The degree is therefore $25$ and the root number is $1$.

\section{Locating the zeros}\label{sec:zeros}

In this section all estimates are uniform on the closed rectangle
\[
 \mathcal B=\{s=\sigma+i\tau: 11/20\le\sigma\le23/40,\ |\tau|\le3\}.
\]
In particular $|A_N(s)|\asymp N^{50\sigma}$ there.
Let
\[
 g_s(r)=\int_1^\infty e^{-\pi tr^2}
       \left(t^{25s/2}+t^{25(1-s)/2}\right)\frac{\dd t}{t}.
\]
Then \eqref{theta} gives $\Lambda_N(s)=\int g_s\dd V(a)$.

\begin{lemma}\label{cut}
Uniformly on $\mathcal B$,
\[
 F_N(s)= A_N(s)^{-1}\sum_{n<Y}a(n)g_s(r_n)+O(N^{-5/2}).
\]
\end{lemma}
\begin{proof}
For $t\ge1$ each power of $t$ has modulus at most $t^{25\sigma/2}$. The change of variable $v=tr^2$ gives
\[
 |g_s(r)|+|rg_s'(r)|\ll r^{-25\sigma},
 \qquad \sup_{r>0} r^{15}|g_s(r)|\ll1 ,
\]
where the second assertion uses exponential decay for $r\ge1$ and
$25\sigma<15$ for $r<1$. The derivative introduces a factor $-2\pi v$
after multiplication by $r$.
By \eqref{split} and $\norm z\ll1$ the term with $DK(I+K)^{-1}$
contributes $O(N^{-5}N^{30})=O(N^{25})$ to $\Lambda_N$.
For the term $(I-D)V(z)$, use \eqref{nodes} and the derivative
bound to obtain, for $r\ge R$,
\[
 \left|g_s(r)-\int g_s(u)\dd D_r(u)\right|
 \ll N^{-10} r^{-5-25\sigma}
 \le N^{25\sigma-20} r^{-15}.
\]
Here $r^{10-25\sigma}\le R^{10-25\sigma}$. As $\wt{V(z)}\ll N^{30}$,
the contribution is $O(N^{10+25\sigma})$. Below $R$, $D_r=0$ and
$z_n=a(n)$ for $n<Y$. After division by $|A_N(s)|$ the total error is
\[
 O(N^{25-50\sigma}+N^{10-25\sigma})=O(N^{-5/2}).\qedhere
\]
\end{proof}

\begin{proposition}\label{approx}
Uniformly for $s\in\mathcal B$,
\[
 F_N(s)=\zeta(25s)(1-N^{9-16s})+O(N^{-5/2}).
\]
\end{proposition}
\begin{proof}
For $p\le Y$ outside $\spc$ the local denominator is $1-X^{25}$.
For $p\in\spc$ it is $(1+X)(1-X^{24})$.
For $p,q\in\spc$ one has $pq>N^{32}>Y$, including when $p=q$.
Thus the only nonzero coefficients below $Y$ are
\[
  a(k^{25})=1\quad(k<N),\qquad
  a(pk^{25})=-1\quad(p\in\spc,\ k<(Y/p)^{1/25}).
\]
Indeed $k<N$ has no prime divisor in $\spc$. Each prime from $\spc$
can occur only to the first power, and the coefficient of $X$ in
$1/P_{-1}(X)$ is $-1$. All other prime exponents are multiples of $25$.

For $0<r<1$ complete the first gamma integral in $g_s$ down to zero.
This adds $O(1)$, while the reflected integral is $O(r^{-25(1-\sigma)})$.
It follows that
\[
 g_s(r_n)=A_N(s)n^{-s}+O\left(N^{50(1-\sigma)}n^{-(1-\sigma)}\right)
 \qquad(n<Y).
\]
Summing over the two sets of indices above and dividing by
$|A_N(s)|$ gives an error
\[
 \ll N^{50(1-2\sigma)}
 \left(1+N^{9-16(1-\sigma)}\right)
 \sum_{k\ge1} k^{-25(1-\sigma)}
 \ll N^{-16/5}.
\]
Here $25(1-\sigma)>1$ uniformly and the larger exponent of $N$ is
$50(1-2\sigma)+9-16(1-\sigma)=43-84\sigma\le-16/5$.
Thus the main term in Lemma~\ref{cut} can be replaced by
\[
 \sum_{n<Y}a(n)n^{-s}
 =\sum_{k<N}k^{-25s}-
   \sum_{p\in\spc}p^{-s}\sum_{k<(Y/p)^{1/25}} k^{-25s}.
\]

Extending each $k$-sum to infinity gives
$\zeta(25s)(1-\sum_{p\in\spc}p^{-s})$.
Since $(Y/p)^{1/25}\asymp N^{9/25}$ for $p\in\spc$, the tails contribute
\[
 \ll N^{1-25\sigma}
 +N^{9-16\sigma+(9/25)(1-25\sigma)}
 \ll N^{-4}.
\]
Finally $p/N^{16}=1+O(N^{-16/5})$ on the block and $|s|$ is bounded,
so $\sum_{p\in\spc}p^{-s}=N^{9-16s}+O(N^{9-16\sigma-16/5})$.
The error is $O(N^{-3})$. Combining the estimates proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
At $s=11/20$ and $s=23/40$ the values of $9-16s$ are $1/5$
and $-1/5$, respectively. Thus Proposition~\ref{approx} already
gives $F_N(11/20)<0<F_N(23/40)$ for large $N$.

For the number and location of the zeros put
\[
 s_j=\frac9{16}+\frac{2\pi i j}{16\log N},\qquad
 w=16(\log N)(s-s_j).
\]
Each center has $|\im s_j|\le2$ and is at distance $1/80$ from
either vertical side of $\mathcal B$. For large $N$ the disks lie in
$\mathcal B$, and the distance between successive centers is $2\pi$
times the radius. On $|w|=1$,
\[
 |1-N^{9-16s}|=|1-e^{-w}|\ge1-\sum_{k\ge2}\frac1{k!}=3-e>0.
\]
The Euler product converges absolutely for $\re(25s)>1$, so
$|\zeta(25s)|$ is bounded away from zero on $\mathcal B$.
The only zero of $1-e^{-w}$ in $|w|<1$ is $w=0$, and it is simple.
Thus the main term has one zero in each disk. By Proposition~\ref{approx}
and Rouch\'e's theorem the same holds for $F_N$, counting multiplicities.
Conjugation fixes the central disk and interchanges the disjoint disks
for $j$ and $-j$. Consequently the zero for $j=0$ is real and the zeros
for $j=1$ and $j=-1$ form a nonreal conjugate pair. All the zeros so
obtained are simple and lie in the open critical strip,
where the gamma factor is regular and nonzero.
\end{proof}

\newpage
\section{The two cases for the zeta function}\label{sec:prime}

Taking $j=1$ and $j=-1$ in Theorem~\ref{main} and using Guth and
Maynard \cite[Corollary~1.3]{GM} proves the Main Theorem.
The proof in Lean only needs \eqref{primes} when $\zeta$ has no
zero in $1/2<\sigma<1$. In this case an integrated Perron formula
and a second difference give the required lower bound.

\subsection{The zeros of the zeta function}
Put $Z(s)=(s-1)\zeta(s)$ for $s\ne1$ and $Z(1)=1$.
Partial summation for $\sigma>1$ and analytic continuation give
\begin{equation}\label{zeta}
 Z(s)=s\{1+(s-1)I(s)\},\qquad
 I(s)=\int_1^\infty(\lfloor u\rfloor-u)u^{-s-1}\dd u
 \quad(\sigma>0).
\end{equation}
Here $|I(s)|\le1/\sigma$. For real $s$ in $1/2<s<1$ this gives
$|(s-1)I(s)|\le(1-s)/s<1$ and hence $Z(s)\ne0$.

The Euler product gives nonvanishing for $\sigma>1$.
On $\sigma=1$ the argument of de la Vall\'ee Poussin
\cite[\S3.3]{Titch} applies. For $x>1$ and real $t$,
\[
 \zeta(x)^3|\zeta(x+it)|^4|\zeta(x+2it)|\ge1,
\]
by applying $3+4\cos u+\cos(2u)=2(1+\cos u)^2\ge0$ to each term
of the logarithmic series. If $t\ne0$ and $\zeta(1+it)=0$, the left
side is $O_t(x-1)$ as $x$ decreases to $1$, a contradiction.
Hence every zero of $Z$ with $\sigma>1/2$ is nonreal and lies in
$1/2<\sigma<1$.

\subsection{The estimate for primes}

\begin{lemma}\label{short}
Suppose $Z(s)\ne0$ for $\sigma>1/2$. For all sufficiently large real $x$,
\[
 \pi(x+x^{4/5})-\pi(x)\ge\frac{x^{4/5}}{16\log x}.
\]
\end{lemma}
\begin{proof}
Put $L(s)=Z'(s)/Z(s)$. First,
\begin{equation}\label{logder}
 |L(\sigma+it)|\ll (1+|t|)^{1/2}\qquad(11/20\le\sigma\le2).
\end{equation}
To see this, fix $t$ and put $c=2+it$. The absolutely convergent
Dirichlet series for $1/\zeta(c)$ gives $|Z(c)|\ge1/\zeta(2)$.
On $|w|<3/2$ choose the holomorphic logarithm $g$ of $Z(c+w)/Z(c)$
with $g(0)=0$. By \eqref{zeta}, $|Z(c+w)|\ll(1+|t|)^2$, whence
$\re g(w)\le C\log(2+|t|)$ for an absolute constant $C$.
Applying the Borel--Carath\'eodory theorem on $|w|\le119/80<3/2$
gives $|g(w)|\ll\log(2+|t|)$ for $|w|\le59/40$. Cauchy's estimate on
circles of radius $1/40$ gives the same bound for $|g'(w)|$
when $|w|\le29/20$. Since $g'(w)=L(c+w)$ and $2-11/20=29/20$,
this proves \eqref{logder}.

Let $\Lambda_{\rm v}$ denote the von Mangoldt function and put
\[
 R(x)=\sum_{n\le x}\Lambda_{\rm v}(n)(x-n),\qquad
 \kappa(s)=\frac1{s(s+1)},\qquad
 \mathcal I_a(f)=\frac1{2\pi}\int_{\R}f(a+it)\dd t.
\]
For $a>0$ the function equal to $e^{-au}-e^{-(a+1)u}$ for $u>0$
and to zero for $u\le0$ is continuous. Its Fourier transform with
kernel $e^{-itu}$ is $\kappa(a+it)$. Thus Fourier inversion at
$u=\log y$ gives
\[
 \mathcal I_a(y^s\kappa(s))=\max(1-1/y,0)\qquad(y>0).
\]
In particular the value at $y=1$ is zero. Take $a=2$ and $y=x/n$,
multiply by $x\Lambda_{\rm v}(n)$ and sum over $n$. For $x>1$ this gives
\[
 R(x)=x\mathcal I_2\left(\left(\frac1{s-1}-L(s)\right)
                          x^s\kappa(s)\right),
\]
since $\sum_{n\ge1}\Lambda_{\rm v}(n)n^{-s}=-\zeta'(s)/\zeta(s)
=1/(s-1)-L(s)$. Absolute convergence of the series on $\sigma=2$
and integrability of the kernel justify the interchange.

Since $\kappa(s)/(s-1)=\tfrac12\{\kappa(s-1)-\kappa(s)\}$,
the same inversion formula evaluates the pole term. For $x>1$ it gives
\[
 \begin{split}
 x\mathcal I_2\left(\frac{x^s\kappa(s)}{s-1}\right)
   &=\frac{x}{2}\big\{x\mathcal I_1(x^s\kappa(s))-
                           \mathcal I_2(x^s\kappa(s))\big\}\\
   &=\frac{x}{2}(x-1)(1-1/x)=\frac{(x-1)^2}{2}.
 \end{split}
\]
In the integral containing $L(s)$ move the line to $\sigma=11/20$. There are no poles in between, and by
\eqref{logder} the integrand is $O(x^\sigma(1+|t|)^{-3/2})$.
Thus the horizontal integrals tend to zero and
\begin{equation}\label{riesz}
 R(x)=\frac{(x-1)^2}{2}+O(x^{31/20}).
\end{equation}

Take $h=x^{4/5}$. By \eqref{riesz} the second difference satisfies
\[
 R(x+h)-2R(x+h/2)+R(x)
     =\frac{h^2}4+O(x^{31/20})\ge\frac{h^2}8
\]
for large $x$, since $h^2=x^{32/20}$ and $x+h\le2x$. The weight of
$\Lambda_{\rm v}(n)$ in this difference is
\[
 \begin{cases}
  n-x,&x<n\le x+h/2,\\
  x+h-n,&x+h/2<n\le x+h,\\
  0,&\text{otherwise}.
 \end{cases}
\]
It is at most $h/2$, so
\[
 \sum_{x<n\le x+h}\Lambda_{\rm v}(n)\ge h/4.
\]
For $k\ge2$, $p^k\le2x$ implies $p\le\sqrt{2x}$. For each such $p$,
summing $\log p$ over the exponents with $p^k\le2x$ gives at most
$\log(2x)$. The contribution from higher powers is therefore
$O(\sqrt x\log x)=o(h)$. This leaves at least $h/8$ from primes,
each contributing at most $\log(2x)\le2\log x$, as required.
\end{proof}

\begin{proof}[Proof of the Main Theorem]
Suppose first that $Z(\rho)=0$ for some $\re\rho>1/2$. By the
observations preceding Lemma~\ref{short}, $1/2<\re\rho<1$ and
$\im\rho\ne0$. Since $\zeta(\bar\rho)=\overline{\zeta(\rho)}$, taking the
conjugate if necessary gives $\im\rho>0$.
Put $F(s)=\zeta(s)^{25}$. Its coefficients are $d_{25}(n)$, its local
denominators are $(1-X)^{25}$, and $b(p^k)=25/k$.
The completed function is
\[
 \big\{\pi^{-s/2}\Gamma(s/2)\zeta(s)\big\}^{25}.
\]
There are $25$ copies of $\Gamma(s/2)$ and $Q=\pi^{-25/2}$. The
functional equation for $\zeta$ \cite[\S2.1]{Titch} gives root number~$1$.

For completeness, \eqref{zeta} gives $Z(s)\ll(1+|s|)^2$ for
$\sigma\ge1/4$. For $\sigma\le1/4$ and $|s|\ge1$, use the functional
equation in the form
\[
 Z(s)=\frac{1-s}{s}\,2^s\pi^{s-1}\sin(\pi s/2)\Gamma(1-s)Z(1-s).
\]
Since $|\Gamma(1-s)|\le\Gamma(1-\sigma)$, Stirling's formula gives
$|Z(s)|\le\exp(O(|s|\log(2+|s|)))$ there. Hence
$(s-1)^{25}F(s)=Z(s)^{25}$ is entire of finite order.
Thus $F\in\Sclass$ and $F(\rho)=F(\bar\rho)=0$.

If $Z$ has no zero in $\sigma>1/2$, Lemma~\ref{short} gives
\eqref{primes}. Theorem~\ref{main} with $j=1$ and $j=-1$ now gives
the required pair for every sufficiently large $N$.
\end{proof}

\newpage
\section{Formalization}

The formalization \cite{Formal} uses Lean~4.28.0 and Mathlib v4.28.0.
The Main Theorem is \id{SelbergZeros.Paper.degree25_counterexample}.
In \id{SelbergZeros.Review.expanded} the conditions for membership
of the Selberg class and the conclusions about the local factors and
the two zeros are written out in full. The identification of the coefficients in the
Dirichlet series with those obtained by expanding the Euler product
follows from uniqueness of the coefficients of an absolutely convergent
Dirichlet series.

For the functional equation in Section~\ref{sec:axioms} only the
values of the measure on Gaussians are needed. The Lean proof of
the correction works in the dual of the space of bounded real
functions of the radius. With the normalization $N^{-30}r^{-15}$,
the mass at $r_n$ becomes $a(n)n^{-3/5}$. The corresponding tests
are $r^{15}e^{-\pi t r^2}$ for $t>0$.

Section~\ref{sec:euler} obtains \eqref{Uestimate} by summing over tuples
of primes. In Lean a recurrence on the least prime divisor gives the
bounds for finite sums. Passing to the limit gives \eqref{Uestimate}.

The formal proof of Theorem~\ref{main} assumes \eqref{primes}.
The proof of the Main Theorem is unconditional, since either
$\zeta(s)^{25}$ gives the required example or Lemma~\ref{short}
proves \eqref{primes}.

The Lean kernel checked the proof and its dependencies a second
time, starting from an empty environment. The only axioms used were \id{propext},
\id{Classical.choice} and \id{Quot.sound}.

\subsection*{Use of AI tools}
The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof came from
GPT-6.3 Astra. The author is responsible for the content.

\subsection*{Data availability}
The original preprint is deposited on Zenodo \cite{First}.
Version~2 \cite{Formal} includes the Lean source files, a guide to
the proof, the logs of the checks and the commands for reproducing them.

\end{document}